\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{pine}{HTML}{006453}
\definecolor{ink}{HTML}{122F35}
\usepackage[colorlinks=true,allcolors=pine,pdfencoding=auto,
 pdftitle={Sharp average degrees for Frankl-completeness of linear set systems},
 pdfauthor={Shenhao Huang},pdfsubject={Research draft, version 1. Primarily AI-generated, without independent human peer review.},
 pdfkeywords={Frankl-completeness, union-closed sets, linear hypergraphs, degree thresholds, integer rounding, Lean}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\rev}{4dae46b2d95d8808e1bd28dad5875a4a81df3027c6b1a202bc14c7fad6ac5402}
\newcommand{\src}[2]{\href{https://github.com/shenhuang343/frankl/blob/\rev/#1}{#2}}
\newcommand{\tree}{\href{https://github.com/shenhuang343/frankl/tree/\rev}{source tree}}
\newcommand{\lean}[1]{\src{formal/Frankl/#1.lean}{\texttt{#1}}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\ep}{\varnothing}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cF}{\mathcal F}
\newcommand{\cA}{\mathcal A}
\newcommand{\typ}{\{0,1\}^2}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\av}{\overline{d}}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{pine} EXTREMAL SET THEORY \quad / \quad RESEARCH PREPRINT \quad / \quad v1}
\par\medskip
\noindent{\color{ink}\LARGE\bfseries Sharp average degrees for\\[3pt]Frankl-completeness of linear set systems}\par\medskip
\noindent\href{https://orcid.org/0009-0009-0442-9959}{\textbf{Shenhao Huang}}
\hfill 29 December 2026\par\medskip
\hrule\smallskip
\begin{abstract}
A prescribed system of sets is Frankl-complete if every union-closed extension
has a point of the original support in at least half its members. For linear
systems of seven-element sets, the sharp sufficient average degree for
Frankl-completeness is $95025/9068$. More generally, for $k\ge7$ with
$\binom{k}{2}$ dividing $2^{k-1}-1$, we determine the exact supremum of
the average degrees of non-complete linear $k$-uniform systems. A quadratic
test uses four point weights to account for two integer constraints.
We realize the resulting equality conditions at every size allowed by the
reduced edge-to-point ratio. Each connected realization loses completeness
on deletion of any edge. We also give a stability estimate for systems
approaching the supremum from below.
\end{abstract}
\noindent{\small\textbf{Status.} Primarily AI-generated research preprint.
The supremum theorem has a Lean formalization. The minimum-size and
stability arguments require separate review. No independent human peer review.}

\section{The threshold}
Let $P$ be a nonempty finite collection of distinct $k$-element sets,
called edges. Put $V=\bigcup P$, $n=|V|$, $m=|P|$ and
$\av(P)=km/n$. The system is \emph{linear} if any two distinct edges
meet in at most one point. Connectivity refers to the bipartite
incidence graph on $V$ and $P$.

An extension is a finite family $\cF$ of finite sets containing $P$ and
closed under pairwise unions. Extra points are allowed. Call $P$
\emph{Frankl-complete} (FC) if in every extension some point of $V$
belongs to at least half the members. Call $P$ \emph{minimal FC} if it
is FC and each proper subsystem fails to be FC on its own support.
The empty system has no point to witness completeness. The failure
of FC permits abundant extra points and leaves the general union-closed
sets conjecture open.

Write $\tau_k=\sup\{\av(P):P\text{ linear, }k\text{-uniform and non-FC}\}$.
Throughout let $r=k-1$, $D_s=2^s-1$ and $D=D_r$.
\begin{theorem}\label{thm:main}
Suppose $k\ge7$ and $\binom{k}{2}\mid D$. Then
\begin{equation}\label{eq:main}
 \boxed{\displaystyle \tau_k=\frac{D}{k-1}-
   \frac{k-1}{k+1}\frac{kD}{4D^2-k}.}
\end{equation}
Every linear $k$-uniform system of average degree at least $\tau_k$ is
FC. Write $\tau_k/k=m_0/n_0$ in lowest terms. For every positive
integer $t$ there is a connected linear minimal FC system with
$tn_0$ points and $tm_0$ edges. Deleting any one edge preserves its
support and gives a non-FC system of average degree $\tau_k-k/(tn_0)$.
\end{theorem}

For example,
\[
 \tau_7=\frac{95025}{9068},\qquad
 \tau_{19}=\frac{1053461539790709}{72335739415}.
\]
At $k=7$ this says that $9068m\ge13575n$ suffices. One cannot lower
the required average even though every system exactly at that average
is FC. A smallest realization has $9\,068$ points and $13\,575$ edges.
Its construction and the numerical checks appear below.
The admissible $k$ through $3000$ are
$7,19,43,127,163,379,487,883,1459,2647$.
We make no assumption about how often the divisibility holds.

\paragraph{Context.}
Poonen's criterion \cite{poonen,errata} tests a common weight vector
against families stable under union with the generators.
For linear systems, Long \cite[Theorems 1 and 2]{long} gives a local
criterion and proves sufficiency of $D/r$ in the uniform case. His
bound also applies to fractional pair packings. We treat linear systems.
The improvement in \eqref{eq:main} is of order $k\,2^{-k}$.
For general $k$ the \src{fc/second.md}{two-step rounding argument}
in \cite{project} provides estimates. It does not imply that the
expression in \eqref{eq:main} is exact without the hypothesis.

\paragraph{Approach.}
The quadratic test of Section~\ref{sec:quad} has enough freedom to
adapt to integer degrees. Near $D/r$ the relevant degrees are the two
adjacent integers. On an edge we count the higher-degree points. At a
point we then count the incident edges with the larger of two target
counts. This second distinction produces four point types. We choose
their weights so that a lower bound for the quadratic form has
nonnegative integer-rounding errors, yet admits equality at a positive
eigenvector. Margins of a $4\times4$ incidence table determine a
realization. Two constructions separate the exact supremum from the
question of smallest order.

\section{Local weights and a quadratic test}\label{sec:quad}
The proofs here include the ingredients we need from the local
criterion of Long \cite{long}. For $q\ge0$ on $V$ put
\[
 q(W)=\sum_{j\in W}q_j,\qquad
 \beta_i(E;q)=\min_{\ep\ne W\subseteq E\setminus\{i\}}
             \frac{q(W)}{D_{|W|}},\qquad
 T_i(q)=\sum_{E\ni i}\beta_i(E;q).
\]
The set $E\setminus\{i\}$ is the petal of $E$ at $i$.

\begin{lemma}[Local criterion and alternative]\label{lem:local}
For linear $P$ with $k\ge2$, completeness is equivalent to the existence
of $q\ge0$, $\sum_i q_i=1$, satisfying $q_i\le T_i(q)$ for all $i$.
In the non-FC case there is a positive vector $y$ with $T_i(y)<y_i$
for every $i$.
\end{lemma}
\begin{proof}
We first give the sufficiency argument by charging missing points
\cite[Section 2]{long}. Given such a $q$, choose
$0\le a_{iE}\le\beta_i(E;q)$ summing to $q_i$ at each point.
In an extension $\cF$ pair opposite rows in direction $i\in V$
whenever both are present. An unpaired omission of $i$ is a deficit
of weight $q_i$, an unpaired occurrence a credit of that weight.
For each deficit $(X,i)$ and each $E\ni i$, send $a_{iE}$ to an
inclusion-minimal row $Y$ satisfying
\[
 X\cup\{i\}\subseteq Y\subseteq X\cup E.
\]
The upper endpoint is available by union closure. Put $B=Y\setminus X$.
Then $i\in B\subseteq E$ and $|B|\ge2$.

Fix a receiving row $Y$. Say $i$ forces $j$ if every row contained
in $Y$ that contains $i$ also contains $j$. For each assignment its
center $i$ forces every $j\in B$. Indeed, uniting a row witnessing
failure with $X$ would contradict minimality. Now suppose two
assignments to $Y$ have overlapping differences $B,B'$. Since the
first center forces a point omitted by $X'=Y\setminus B'$, the
first center belongs to $B'$, and conversely the second belongs
to $B$. Hence the two centers force each other.

Partition the centers at $Y$ into classes $C$ by mutual forcing,
and write $R_C$ for the union of all differences with center in $C$.
These unions are disjoint by the overlap argument. Each difference
contains its center's entire class since $X$ omits the center. Thus
$C\subseteq B\subseteq E\cap R_C$. By transitivity each member of $C$ forces every point of $R_C$. A point $j\in R_C$ forced by
a distinct point of $C$ gives a credit at $Y$, as $Y\setminus\{j\}$
would violate the forcing relation.

If $C=\{i\}$, fix an edge $E$ contributing an assignment.
For $U=E\cap R_C$ there are at most $D_{|U|-1}$ possibilities for $B$,
each determining $X$. Thus $q(U\setminus\{i\})$ pays the charges.
These sets are disjoint across edges by linearity. If $b=|C|\ge2$,
only one edge can contain $C$. Put $U=E\cap R_C$ and $p=|U|$.
There are at most $2^{p-b}$ possibilities for $B$ at each $i\in C$.
With $\pi$ a cycle on $C$, test $U\setminus\{i\}$ and $\{\pi(i)\}$
to get
\[
 2^{p-1}a_{iE}\le q(U)-q_i+q_{\pi(i)}.
\]
Summing shows that all assignments through $C$ cost at most
$b\,2^{1-b}q(U)\le q(R_C)$. Thus total credit covers total deficit,
and some marked point has frequency at least one half.

Now suppose the displayed system of inequalities has no solution.
Minimize $\max_i(q_i-T_i(q))$ on the probability simplex.
By continuity its value $\epsilon$ is positive at a minimizer $y$.
At $(y+\delta e_i)/(1+\delta)$ with $\delta>0$ all differences
other than the $i$th are at most $\epsilon/(1+\delta)$, by
monotonicity and homogeneity. The $i$th must therefore be at
least $\epsilon$. Letting $\delta$ tend to zero gives
$y_i-T_i(y)=\epsilon$ for every $i$, in particular $y_i>0$.

For each $i$ choose minimizing sets $W_E$ for its incident edges.
Take as $H_i$ all subsets of $V$ omitting $i$ and those containing
$i$ and some entire $W_E$. This union-closed family contains $P$.
Write $b_j(H)=2|\{X\in H:j\in X\}|-|H|$. The deleted rows of the
cube contain $i$ and use arbitrary proper subsets of the disjoint
$W_E$. If their number is $L_i$, the balances are
\[
 b_i(H_i)=-L_i,\qquad b_j(H_i)=L_i/D_{|W_E|}\quad(j\in W_E),
\]
with all other balances zero. Hence $\sum_j y_j b_j(H_i)=-L_i\epsilon$.

For completeness we recall the extension argument of \cite{flow}.
Start with $\cF=\bigcap_i H_i$. As long as a marked point $i$ has
$b_i(\cF)\ge0$, let $S=\bigcup\cF$ and introduce a fresh point $u$.
Add all rows
\[
 \{u\}\cup X,\qquad X\in H_i\cup(2^S\setminus2^V).
\]
The rows inside $V$ remain in every $H_i$. A union involving $u$
either has a further exterior point or has its part inside $V$
in $H_i$, so closure persists. The increment of the balance vector
is $b(H_i)$ since both cubes have zero marked balances. Only $i$
can lose balance, and it started that step nonnegative. Consequently
every balance remains at least $-2^n$ while the $y$-weighted sum
drops by at least $\epsilon$ per step. Termination gives an extension
with every marked balance negative, proving the lemma.
\end{proof}

\subsection{A cone of test vectors}
Let $M_P$ be the symmetric matrix with zero diagonal whose $(i,j)$
entry for $i\ne j$ counts edges containing both points. Put
\begin{equation}\label{eq:Q}
 \cQ(c)=c^{\mathsf T}(M_P-D\,\mathrm{Id})c
   =\sum_{E\in P}\left[c(E)^2-\sum_{i\in E}c_i^2\right]
      -D\sum_{i\in V}c_i^2 .
\end{equation}
A feasible vector in Lemma~\ref{lem:local} satisfies $M_Pq\ge Dq$,
by using full petals in the minima. Thus $\cQ(q)\ge0$ is necessary.
The following partial converse permits us to use a different vector
for the quadratic form.

\begin{proposition}\label{prop:quad}
Let $P$ be linear with $k\ge7$. If $c\ne0$ is nonnegative, $3c_i\le4c_j$
whenever $i,j$ share an edge, and $\cQ(c)\ge0$, then $P$ is FC.
\end{proposition}
\begin{proof}
Suppose $P$ is non-FC and take $y$ from Lemma~\ref{lem:local}.
On each edge $E$ abbreviate $\beta_i=\beta_i(E;y)$. We claim
\begin{equation}\label{eq:edge-test}
 D\sum_{i\in E} c_i^2\beta_i/y_i\ \ge\
 c(E)^2-\sum_{i\in E}c_i^2.
\end{equation}
This extends the edge estimate of \cite[Section 3]{long} to varying
$c_i$. We may scale $c$ on this edge alone so $1\le c_i\le4/3$,
unless all entries are zero and there is nothing to prove.

Order the points by $y_1\le\cdots\le y_k$. Let $s$ be the smallest
size of any set attaining one of the minima $\beta_i$. Put $I=[s]$,
$q=s+1$, $A=y(I)$, $C=c(I)$ and $\lambda=\sqrt{D/D_s}$.
Then
\[
 \beta_q=A/D_s,\qquad D\beta_i+y_i\ge D\beta_q+y_q\quad(i\in I).
\]
Indeed, for a fixed size use the lightest allowed points. If a center
attaining size $s$ has index at least $q$, changing the center to $q$
leaves the numerator at size $s$ unchanged and can only raise it at
larger sizes. If that center is $i\in I$, the change subtracts
$y_q-y_i$ from the numerator at each size at least $s$. The quotient
decreases most at size $s$. In either case some minimum for $q$ occurs
at a size at least $s$ by definition, proving the first assertion.
For $i\in I$ use its minimizing size $t\ge s$. Its numerator exceeds
that for $q$ by $y_q-y_i$, and $D_t\le D$ gives the second assertion.

After adding $\sum_{i\in E}c_i^2$ on the left of \eqref{eq:edge-test},
the part on $I\cup\{q\}$ alone is at least
\[
 (\lambda^2 A+y_q)\left(\sum_{i\in I}c_i^2/y_i+c_q^2/y_q\right)
 \ge (\lambda C+c_q)^2
\]
by Cauchy's inequality. For $b=r-s$ it remains to check
$s(\lambda-1)\ge4b/3$, since $C\ge s$ and the remaining $b$ points
have weight at most $4b/3$. After squaring, this is
\[
 (3s+4b)^2D_s\le(3s)^2D_{s+b}.
\]
Equality holds at $b=0$. For $s\ge4$ start at $b=1$, using
$(3s+4)^2\le2(3s)^2$. For $s=1,2,3$ start at $b=6-s$, using
$23^2\le9\cdot63$, $22^2\cdot3\le36\cdot63$ and
$21^2\cdot7\le81\cdot63$. At each subsequent step the left side
grows by a factor at most $(1+4/16)^2<2$ and the right side more
than doubles. This proves \eqref{eq:edge-test}. Summing over edges
and using $T_i(y)<y_i$ at every point shows $\cQ(c)<0$.
\end{proof}

\begin{lemma}\label{lem:min}
Suppose $P$ is connected and $M_PY=DY$ for some positive vector $Y$.
If $P$ is linear and FC, then it is minimal FC.
\end{lemma}
\begin{proof}
For any nonempty FC subsystem $P'$ take its feasible $q$ from
Lemma~\ref{lem:local}, extending $q$ and $M_{P'}$ by zero.
Choose $i$ maximizing $q_i/Y_i=\alpha>0$. Then
\[
 Dq_i\le(M_{P'}q)_i\le\alpha(M_{P'}Y)_i
       \le\alpha(M_PY)_i=Dq_i.
\]
All edges at $i$ survive, and every neighbor has the same maximal
ratio. Connectivity gives $P'=P$.
\end{proof}

\section{Four weights and an integer lower bound}\label{sec:four}
We derive a lower bound for \eqref{eq:Q} that is affine in $m,n$.
For a point $i$ let $d_i$ denote its degree. Fix nonnegative integers
$a,h$. The first bit $s_i=\ind_{d_i>a}$ counts the higher degree
class. For each edge and point set
\[
 u_E=\sum_{i\in E}s_i-h,\qquad t(i)=\sum_{E\ni i}u_E.
\]
Fix integers $t_0,t_1$ and reals $0<x\le y$ with $3(y+1)\le4x$.
Write $x_s=x+(y-x)s$ and put
\[
 z_i=\ind_{t(i)>t_{s_i}},\qquad Y_i=x_{s_i}+z_i .
\]
The aim is for equality to allow $d_i\in\{a,a+1\}$ and $u_E\in\{0,1\}$.
In that case $t(i)$ counts precisely the incident edges with $h+1$
higher-degree points.

Define the following constants, where $T$ is the edge weight before
adding the bits $z_i$ and $G$ is the slope of a line below the square
at the allowed integer arguments.
\begin{align*}
 T(v)&=kx+(h+v)(y-x),&
 G(v)&=2(T(v)+h)+1,\\
 \cA(v)&=T(v)^2-h(h+1),&
 g&=G(1)-G(0)=2(y-x).
\end{align*}
Define the incidence and degree coefficients by
\begin{equation}\label{eq:params}
\begin{aligned}
 U_s&=(a+s)G(0)-(D+a+s)(2x_s+1)+g(t_s+1),\\
 C_s&=-(D+a+s)x_s^2-U_s t_s,\\
 W&=\cA(1)-\cA(0)+(k-h-1)U_0+(h+1)U_1,\\
 p&=C_1-C_0+(a+1)W,\\
 R&=\cA(0)-hW+kp,\qquad B=ap-C_0,\\
 H&=(y-x)^2+U_1-U_0 .
\end{aligned}
\end{equation}
\begin{lemma}\label{lem:plan}
Suppose that
\begin{equation}\label{eq:conditions}
\begin{gathered}
 0\le U_s\le g\quad(s=0,1),\qquad G(0)\ge2y+1,\qquad H\ge0,\\
 p+x^2\ge G(0)-2x-1,\qquad W\ge p+y^2 .
\end{gathered}
\end{equation}
Then
\begin{equation}\label{eq:plan}
 \cQ(Y)\ge Rm-Bn .
\end{equation}
\end{lemma}
\begin{proof}
Give each incidence $(i,E)$ the value
\[
 b(i,E)=G(u_E)z_i+Ws_i-U_{s_i}u_E-Y_i^2 .
\]
For the point $i$ write $s=s_i$, $z=z_i$, $d=d_i$ and $t=t(i)$.
The point remainder $\sum_{E\ni i}b(i,E)-DY_i^2-dp+B$ is
\begin{align*}
 &\begin{cases}
 U_s(t_s-t),&z=0,\\
 (g-U_s)(t-t_s-1),&z=1
 \end{cases}\\
 &\quad+
 \begin{cases}
 (a-d)\big[p+x^2-(G(0)-2x-1)z\big],&s=0,\\
 (d-a-1)\big[W-p-y^2+(G(0)-2y-1)z\big],&s=1 .
 \end{cases}
\end{align*}
Indeed the first term is the value obtained formally at degree
$a+s$ with $t$ held fixed, and the second is the correction for
the actual degree. Both are nonnegative by \eqref{eq:conditions}
and integrality of $t$.

For $E$ write $v=u_E$, $Z=\sum_{i\in E}z_i$. The edge remainder
equals
\begin{align*}
 Y(E)^2-\sum_{i\in E}Y_i^2-\sum_{i\in E}b(i,E)-\cA(0)+hW
   &=(Z-h)(Z-h-1)+H v(v-1).
\end{align*}
To see this expand $Y(E)=T(v)+Z$. The term involving $Z$ is obtained
from $Z^2-(2h+1)Z$ by adding $h(h+1)$. The remaining quadratic in
$v$ vanishes at $0,1$ by the choice of $W$ and has leading coefficient
$H$. The product of two consecutive integers is nonnegative even when
both are negative. Summing the two kinds of remainders gives exactly
$\cQ(Y)-Rm+Bn$ since $\sum_i d_i=km$.
\end{proof}

\subsection{A choice of parameters giving the threshold}\label{sec:parameters}
Assume the hypotheses of Theorem~\ref{thm:main}. We can write
\begin{equation}\label{eq:hu}
 k=2h+1,\qquad D=kh(2u+1),\qquad h\ge3\text{ odd},\quad u\ge1 .
\end{equation}
Indeed, $r$ cannot divide $2^r-1$. This is clear for even $r$.
Otherwise, for the least prime divisor $p_*$ of $r$ the order of $2$
modulo $p_*$ would divide both $p_*-1$ and $r$, hence would be one,
which is impossible. If $k$ were even, $r$ would divide $\binom{k}{2}$
and thus $D$. Since $k$ is odd, $kh=\binom{k}{2}$ divides the odd
number $D$. Finally $D>\binom{k}{2}$ at $k=7$ and the ratio increases
thereafter, since $D$ more than doubles at each step while the binomial
coefficient grows by the factor $(k+1)/(k-1)$.

Put
\begin{equation}\label{eq:xvalues}
\begin{aligned}
 A&=h(2u+1)=D/k,& F&=(k+1)A,& a&=ku+h,\\
 \ell&=(A-1)/2,& J&=4kA^2-1,& X&=(F+1)(a+\ell/h).
\end{aligned}
\end{equation}
Then $D=2ha+h$ and $a=\lfloor D/r\rfloor$. In Lemma~\ref{lem:plan} take
\[
 x=X,\quad y=X+F,\quad t_0=\ell,\quad t_1=\ell+u+1 .
\]
We have $F\ge72$ and $X\ge10(F+1)$, so $3(y+1)\le4x$ and
$G(0)\ge2y+1$. Substituting \eqref{eq:xvalues} into
\eqref{eq:params} gives
\begin{equation}\label{eq:identities}
\begin{aligned}
 g&=2F,\qquad U_s=F+1-2s,\qquad H=F^2-2,\\
 p+x^2-G(0)+2x+1&=(F-1)^2(F+1),\\
 W-p-y^2&=F^2(F-1),\\
 2hR&=(h+1)^2(F^2-1)J,\\
 4hB&=(h+1)(F^2-1)\big[(h+1)(2u+1)J-2hA\big].
\end{aligned}
\end{equation}
One can verify these identities with just the variables $h,u$ by
clearing denominators using $2hX=(F+1)(2ha+A-1)$.
Thus \eqref{eq:conditions} holds and $R>0$. Since $4D^2-k=kJ$,
\[
 \frac{kB}{R}=\frac{k(2u+1)}{2}-\frac{khA}{(h+1)J}
 =\frac{D}{k-1}-\frac{k-1}{k+1}\frac{kD}{4D^2-k}=:\theta.
\]
If $\av(P)\ge\theta$, then $Rm\ge Bn$ and Lemma~\ref{lem:plan} gives
$\cQ(Y)\ge0$. Proposition~\ref{prop:quad} proves FC, including equality.

\section{Incidence counts at equality}\label{sec:pattern}
We seek linear realizations where both local remainders vanish and
$Y$ is an eigenvector of $M_P$ with eigenvalue $D$. Label points by
$(s,z)\in\typ$ and edges by $(j,o)\in\typ$. At any object prescribe
the total incidence count, and the counts of opposite objects with
first or second bit one, as follows.
\begin{equation}\label{eq:table}
\begin{array}{lccc}
\toprule
\text{Object} &\text{Degree} &\text{First bit one} &\text{Second bit one}\\
\midrule
\text{Point }(s,z)&a+s&\ell+(u+1)s+z&\ell+s+(u+s)z\\
\text{Edge }(j,o)&k&h+j&h+o\\
\bottomrule
\end{array}
\end{equation}
The last two counts may overlap. The first two entries of the point
row and both edge margins ensure that $s=s_i$, $u_E=j$,
$t(i)=t_s+z$ and $Z=h+o$. Thus $z=z_i$ and all remainders in
Lemma~\ref{lem:plan} are zero.

\begin{lemma}\label{lem:realise}
In any linear realization of \eqref{eq:table}, each connected component
is minimal FC of average degree $\theta$.
\end{lemma}
\begin{proof}
The weight $Y_i=X+Fs+z$ sums to $T_*+Fj+o$ on an edge of type $(j,o)$,
where $T_*=kX+hF+h$. The last point margin was chosen so that
\begin{equation}\label{eq:eig}
 (a+s)T_*+F(\ell+(u+1)s+z)+\ell+s+(u+s)z
       =(D+a+s)(X+Fs+z).
\end{equation}
Indeed substitute \eqref{eq:xvalues}, using $s^2=s$. Subtracting
$(a+s)Y_i$ shows that $M_PY=DY$. This holds separately in each
component. There $\cQ(Y)=0$ and the remainders vanish, so
$Rm=Bn$ with the component's own counts. Sufficiency at $\theta$ and
Lemma~\ref{lem:min} give the assertion.
\end{proof}

\subsection{A positive integer table}
We give explicit numbers of objects and incidences. In both parts
order the types as $00,01,10,11$. Put $B_\pm=2D\pm(h+1)$.
Use the following point populations $N_i$ and edge populations $M_c$,
where the indices in this subsection refer to types.
\begin{equation}\label{eq:pops}
\begin{aligned}
 N_{00}&=(F+h-1)B_+,& N_{01}&=(h+1)(2A+1)B_-,\\
 N_{10}&=(F-h+1)B_-,& N_{11}&=(h+1)(2A-1)B_+,\\
\end{aligned}
\end{equation}
\begin{equation}\label{eq:epops}
\begin{aligned}
 M_{00}&=(h+1)\big[h(2u+1)(2u+3)-u-1\big]B_+,\\
 M_{01}&=\big[h(h+1)(4u^2-1)-h(u+1)+u-1\big]B_-,\\
 M_{10}&=(h+1)\big[h(2u-1)(2u+1)+u\big]B_-,\\
 M_{11}&=\big[h(h+1)(2u+1)(2u+3)+hu-u-2\big]B_+ .
\end{aligned}
\end{equation}
Their sums are
\[
 N=4(h+1)J,\qquad M=2\big[(h+1)(2u+1)J-2hA\big],\qquad
 \frac{M}{N}=\frac{B}{R}.
\]
For point type $i=(s,z)$ let $(d_i,t'_i,w_i)$ be its three entries
in \eqref{eq:table}. In the array $(C_{ic})$ of incidence counts, set
\[
 b_i=\left(\frac{h+1}{2}-s(1-z)\right)M_{01},\qquad
 (C_{ic})_c=\big((d_i-t'_i)N_i-b_i,\ b_i,\
       (t'_i-w_i)N_i+b_i,\ w_iN_i-b_i\big).
\]
Each row has total $d_iN_i$, last two entries summing to $t'_iN_i$,
and second and fourth entries summing to $w_iN_i$. Down a column
$c=(j,o)$ the corresponding three sums are
$kM_c,(h+j)M_c,(h+o)M_c$. These identities follow by substituting
\eqref{eq:pops} and \eqref{eq:epops}. For instance the numbers
$b_i/M_{01}$ are equal except for the third, which is lower by one.
Thus the total is $k$, and the two margins are $h,h+1$ in this
normalized column.

Here is a finite polynomial check of positivity. In the formulas
for $N_i,M_c,C_{ic}$ substitute $h=3+v$ and $u=1+w$.
For each entry expand in monomials $v^p w^q$. The table gives
the ranges starting at zero and the minimum coefficient over the
entire indicated rectangle, across all entries of that kind.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Entries & Number & Max.\ $p$ & Max.\ $q$ & Minimum coefficient\\
\midrule
$N_i$    & 4 & 4 & 2 & 32\\
$M_c$    & 4 & 4 & 3 & 32\\
$C_{ic}$ &16 & 5 & 3 & 16\\
\bottomrule
\end{tabular}
\end{center}
The expansion can be done by replacing each $h^\alpha u^\beta$
by coefficients $\binom{\alpha}{p}3^{\alpha-p}\binom{\beta}{q}$
for $p\le\alpha$, $q\le\beta$. The
\src{fc/central_coefficients.py}{exact coefficient calculation}
also checks all margin identities. All entries are integers, since
$h$ is odd and $\ell$ integral.

\subsection{Splitting into individual positions}\label{sec:split}
A nonnegative $2\times2$ integer array with total and two bit
margins $L(d,t,w)$ can be split among $L$ objects with common
integer requirements $(d,t,w)$. In the order above, the counts at
each object must have the form
\[
 (d-t-b,\ b,\ t-w+b,\ w-b),\qquad
 \max(0,w-t)\le b\le\min(w,d-t).
\]
The average $01$ count lies in this interval. Assign its floor and
ceiling so as to obtain the given total $01$ count. Both are admissible
since the endpoints are integral. This realizes all four totals and
rounds the average of every cell up or down at each object.

Apply this to each row of $C$ on its $N_i$ points and independently
to each column on its $M_c$ edges. In cell $(i,c)$ match the two
lists of $C_{ic}$ positions by any bijection. The result is a
bipartite incidence multigraph satisfying \eqref{eq:table} with
multiplicity. We next eliminate multiple incidences and repeated
pairs of points.

\section{Sharpness by a finite group construction}\label{sec:lift}
The following construction works at large order with no search for a
special matching. Let $I$ denote the positions of the multigraph,
with point map $p$ and edge-label map $e$. For a positive integer $L$
copy both sides by the group
\[
 G=(\mathbb Z/L\mathbb Z)\times(\mathbb Z/3\mathbb Z)^I .
\]
For $b\in I$ write $\delta_b$ for the corresponding unit vector and
set
\[
 d_b=\big(\ind_{s(p(b))=j(e(b))},\,\delta_b\big).
\]
At each label $(E,g)$ use the edge
\[
 \widehat E(E,g)=\{(p(b),g+d_b): e(b)=E\}.
\]
All positions are distinct within each edge. For distinct $b,c$ the
difference $\delta_b-\delta_c$ determines the ordered pair $(b,c)$
by the locations of $1$ and $-1$. Thus the group coordinates of two
points on the same edge determine the two positions, hence $E$ and
then $g$. No two edges have a repeated pair and all edges are distinct.
Conversely each position $b$ belonging to a point $x$ gives exactly
one edge through $(x,g)$ with label $(e(b),g-d_b)$, distinct across
those positions. This proves \eqref{eq:table} in the lifted system.

Every component has at least $L$ points. Indeed at a point of type
$(s,z)$ there are edges of both first bits since
\[
 0<\ell+(u+1)s+z<a+s .
\]
For the upper bound use $a-\ell-u-1=hu+(h-1)/2>0$.
Choose an incident edge of first bit $1-s$. On this edge choose a
point of first bit $1-s$, possible since $0<h+j<k$. The first offset
changes from zero to one, increasing the cyclic coordinate by one.
This walk can continue until every residue is visited.

By Lemma~\ref{lem:realise}, any component is minimal FC of average
degree $\theta$. Deleting one edge preserves support since
$a\ge10$. The resulting non-FC system on $n$ points has average
degree $\theta-k/n\ge\theta-k/L$. Letting $L$ increase proves
\eqref{eq:main}.

\section{The smallest possible scale}\label{sec:small}
The group construction can be very large. To reach $n_0$ points we
first reduce the counts, then use exchanges preserving the types of
all incidences. This proves the remaining assertion of
Theorem~\ref{thm:main}.

\subsection{Common divisor}
Let $v=(h+1)/2$, $c_*=\gcd(v,2u+1)$ and $g_*=\gcd(N,M)$. Then
\[
 g_*=\begin{cases}4c_*&v\text{ even},\\8c_*&v\text{ odd}.\end{cases}
\]
Indeed, $g_*/4=\gcd(2vJ,v(2u+1)J-hA)$. The second argument is
coprime to $J$ because $h\mid A$ and $J=4kA^2-1$.
Its gcd with $v$ is $c_*$ since $\gcd(v,h)=1$.
Its parity is opposite to that of $v$, proving the formula.
Now $B_\pm=2(kA\pm v)$ are divisible by $2c_*$, and by $4c_*$
when $v$ is odd, as $c_*$ is odd. All their multipliers in
\eqref{eq:pops}--\eqref{eq:epops} are even. Thus $g_*$ divides all
$N_i,M_c$ and hence all $C_{ic}$. Divide the three arrays by $g_*$
to obtain $n_i,m_c,C'_{ic}$ with totals $n_0=N/g_*$ and $m_0=M/g_*$
on the two sides. The ratio $m_0/n_0$ is reduced, so every system
of average $\theta$ must have a multiple of $n_0$ points.
Repeat the splitting of Section~\ref{sec:split} on these smaller
arrays.

\subsection{Exchanges}
Put $d=a+1$. A point occurs in at most $d$ positions, and an edge
label has $k$ positions. The closed neighborhood of a point consists
of itself and all points sharing an edge with it. Its size is at most
$1+rd$, even with repetitions.

Take a position of point $x$ in edge $E$, in cell $(i,c)$. We exchange
$x$ with the point $y$ at another position of the same cell, in an
edge $E'$. Forbid the following choices.
\begin{enumerate}
\item The point $y$ belongs to the closed neighborhood of a point at
some other position of $E$.
\item Some position of $E'$ other than the candidate position contains
a point in the closed neighborhood of $x$.
\end{enumerate}
These exclusions also rule out $E'=E$ and $x=y$. The first excludes at
most $rd(1+rd)$ choices, counting points and then occurrences.
For the second there are at most $d(1+rd)$ occurrences of a neighbor,
each with $r$ other positions on its edge. Thus it suffices that
\begin{equation}\label{eq:exchange}
 C'_{ic}>2rd(1+rd).
\end{equation}

First choose a repeated $x$ in $E$, whenever possible.
An allowed exchange increases the number of distinct points on $E$
and does not decrease that number on $E'$. Hence this step terminates.
Now choose a pair occurring in at least two edges and let $x$ be one
of its points on one of those edges. An allowed exchange introduces
only pairs that were previously absent. Nor do the two lists of new
pairs overlap, since $x$ was unique on $E$ and $y$ was unique on $E'$.
The sum over pairs of the excess multiplicity above one decreases.
Thus the procedure ends with distinct linear edges. The incidence
counts by type at every individual point and edge have been preserved.

When $k\ge19$ we have $h\ge9$ and $u\ge766$, since the ratio
$D/\binom{k}{2}$ is increasing and equals $1533$ at $19$.
Use $g_*\le4(h+1)$ and expand
\[
 C_{ic}-4(h+1)\,2rd(1+rd)
\]
at $h=9+v$, $u=766+w$. For each of the sixteen entries all $24$
coefficients with exponents in $[0,5]\times[0,3]$ are positive,
with overall minimum $16$. This is checked by the same binomial
expansion as in Section~\ref{sec:pattern}. Hence
\eqref{eq:exchange} holds.

\subsection{The seven-uniform case}
Of $7\le k<19$ the only admissible value is $7$. Here
$h=3,u=1,a=10,F=72$ and the four values of $3Y$ are
$2482,2485,2698,2701$. We have
\[
 (n_i)_i=(2405,2318,2135,2210),\qquad
 (m_c)_c=(5590,915,1220,5850)
\]
and the reduced table is
\[
 C'=\begin{pmatrix}
 12600&1830&1830&7790\\
 9760&1830&1830&9760\\
 9760&915&3050&9760\\
 7010&1830&1830&13640
 \end{pmatrix}.
\]
The splitting procedure bounds the number of positions of type $i$
on any edge of type $c$ by $\lceil C'_{ic}/m_c\rceil\le3$.
Conversely each point occupies at most $L_c$ positions on edges of
type $c$, with $L_c=2$ for the middle columns and $L_c=7$ for the
outer columns, by $\lceil C'_{ic}/n_i\rceil$.

In the first exclusion count only neighbors of type $i$, at most
$1+3d$ per position. In the second each neighbor occurs at most
$L_c$ times on edges of type $c$, with at most three choices of
partner of type $i$. Thus together the exclusions cost at most
\[
 L_c\big[r(1+3d)+3(1+rd)\big]=405L_c.
\]
The middle columns have minimum $915>810$ and the outer columns
minimum $7010>2835$. This proves the required exchanges can be made
also at $k=7$.

\subsection{Connectivity and every multiple}
Each component has average $\theta$ by Lemma~\ref{lem:realise}
and therefore at least $n_0$ points. This forces the realization
at the reduced size to be connected. Its bipartite incidence graph
has minimum degree at least two. Choose one incidence on a cycle,
so its removal leaves a connected graph. In $t$ copies of the graph
remove this incidence in each copy and reconnect its edge endpoint
to its point endpoint in the next copy cyclically. The new graph
is connected. The edges above distinct original edges can share at
most one point, and the edges above any one edge are disjoint since
each position acts by a permutation of the copies. Counts in
\eqref{eq:table} persist. Lemma~\ref{lem:realise} and the deletion
argument of Section~\ref{sec:lift} now finish the proof of
Theorem~\ref{thm:main}.

\section{Stability and spectral equality}\label{sec:stability}
For fixed admissible $k$ the proof controls the incidence data of a
non-FC system near the bound. Retain the parameters in
Section~\ref{sec:parameters} and the bits from Section~\ref{sec:four}.
Define
\[
 \rho_i=(M_PY)_i-DY_i,\qquad
 \eta=\frac{1}{h(D+a+1)},\qquad
 \Delta=Bn-Rm.
\]
Let $S$ be the sum of the point and edge remainders in
Lemma~\ref{lem:plan}, so that $\cQ(Y)=S-\Delta$.

\begin{theorem}\label{thm:stability}
For a non-FC linear system,
\begin{equation}\label{eq:stable}
 \frac12 S+\eta\sum_i|\rho_i|<\Delta .
\end{equation}
With the types specified below, all but $O_k(\Delta)$ points and edges
satisfy \eqref{eq:table}. The exceptional points have total degree
$O_k(\Delta)$. Each point type $i$ occurs $nN_i/N+O_k(\Delta)$ times
and each edge type $c$ occurs $nM_c/N+O_k(\Delta)$ times.

Among linear systems with largest eigenvalue of $M_P$ at most $D$,
the average is at most $\theta$. Equality holds in this class precisely
for systems admitting \eqref{eq:table}, with the stated proportions exact.
\end{theorem}
\begin{proof}
Since $hY_i$ is integral, each nonzero $|\rho_i|$ is at least $1/h$.
Put $v_i=\eta\sgn(\rho_i)$, taking $\sgn(0)=0$. The perturbed vector
$Y+v$ is positive with ratio at most $4/3$, since
$X\ge10(F+1)$ and $\eta\le1$. Dropping the nonnegative edge squares
from \eqref{eq:Q} gives
\[
 \cQ(v)\ge-\eta^2\sum_{\rho_i\ne0}(D+d_i)
 \ge-\eta\sum_i|\rho_i|-\eta^2\sum_i|d_i-a-s_i|.
\]
The degree term of the point remainder is at least
$(F-1)^2(F+1)|d_i-a-s_i|$ by \eqref{eq:identities}.
Thus the last loss is at most $S/2$. Now expand
$\cQ(Y+v)=\cQ(Y)+2\eta\sum_i|\rho_i|+\cQ(v)$ and apply the strict
negativity required by Proposition~\ref{prop:quad}. This proves
\eqref{eq:stable}.

Use the bits $s_i,z_i$ for points. For an edge use $(u_E,Z-h)$
when both entries are bits, replacing the pair by $(0,0)$ otherwise.
Such a replacement costs at least two in $S$. Incorrect degrees cost
at least one per unit of deviation, which also bounds the sum of
these degrees by $O_k(\Delta)$. There are at most $k$ affected points
per replaced edge. At points of correct degree with no replacement
incident, an incorrect first-bit total costs at least $F-1$ by the
point remainder. If this total is also correct then $\rho_i$ is the
discrepancy in the second-bit total by \eqref{eq:eig}. These bounds
prove the local claims.

Let $s,z,b$ count points with first bit one, second bit one, and
both bits one, respectively. Use $j,o,c$ for the corresponding edge
counts. Counting incidences gives the following relations up to
additive errors $O_k(\Delta)$, denoted by $\simeq$.
\[
\begin{aligned}
 s&\simeq km-an,& j&\simeq (a+1)s-hm,\\
 z&\simeq kj-\ell n-(u+1)s,&
 b&\simeq (h+1)j-(\ell+u+1)s,\\
 o&\simeq az+b-hm,& c&\simeq (\ell+1)s+(u+1)b-ho .
\end{aligned}
\]
For instance, the fourth relation counts incidences with both
first bits one. The last counts incidences with point first bit and
edge second bit one. The bounds on exceptional incidences justify
the errors. These equations determine the six counts successively.
Replacing $m$ by $nM/N$ costs $O_k(\Delta)$ since $M/N=B/R$.
The populations of Section~\ref{sec:pattern} scaled by $n/N$ solve
the resulting exact equations. This proves the asserted proportions.

If the largest eigenvalue is at most $D$, the form $\cQ$ is
nonpositive. Lemma~\ref{lem:plan} gives $\Delta\ge0$ and the
perturbation gives the weak version of \eqref{eq:stable}.
At $\av(P)=\theta$ we have $\Delta=0$, forcing the table exactly.
Conversely the table implies $M_PY=DY$ and for every real vector $v$
\[
 \cQ(v)=-\sum_{E\in P}\sum_{\{i,j\}\subseteq E,\,i\ne j}
 Y_iY_j\left(\frac{v_i}{Y_i}-\frac{v_j}{Y_j}\right)^2\le0 ,
\]
where each unordered pair is counted once within each edge.
The mean follows from Lemma~\ref{lem:realise}.
\end{proof}
Here $\Delta/n=(R/k)(\theta-\av(P))$, so in any non-FC sequence
with average tending to the threshold, the fraction of exceptional
incidences tends to zero. The equality assertion uses the spectral
hypothesis and does not classify all minimal FC systems.

\section{Verification and provenance}
All file links below point to the fixed \tree{} of \cite{project}.
For the arithmetic and finite example, run the following at the
repository root with Python 3.10 or newer and standard shell utilities.
\begin{verbatim}
python3 -IBS fc/central.py | diff -u fc/central.txt -
python3 -IBS fc/central_coefficients.py | diff -u fc/central_coefficients.txt -
python3 -IBS fc/central.py --sets | cmp fc/seven_uniform.txt -
python3 -IBS fc/check_seven.py | diff -u fc/check_seven.txt -
\end{verbatim}
The \src{fc/central.py}{first program} scans through $k=3000$,
evaluates the counts at each admissible value and can generate the
\src{fc/seven_uniform.txt}{seven-uniform edge list}. The
\src{fc/central_coefficients.py}{polynomial calculation} uses exact
rational coefficients for both positivity checks. The
\src{fc/check_seven.py}{separate verifier} reads the list and
reconstructs the point and edge types from the sets. It finds
$285\,075$ distinct unordered point pairs, reaches all $9\,068$ points,
and confirms that each weighted neighbor sum is $63$ times the point
weight. See the \src{fc/check_seven.txt}{recorded output}. These
computations use no search over union-closed extensions.

\paragraph{Formal statements.}
The project uses \src{formal/lean-toolchain}{Lean 4.37.1}.
The \src{formal/Audit.lean}{audit} includes the statements and
axiom checks. The file \lean{ExactAverage} gives
\texttt{strict\_upper}, \texttt{approximants}, \texttt{exact\_average},
\texttt{exact\_seven} and \texttt{exact\_nineteen} in namespace
\texttt{Frankl.FourLevels}. Its parameter $r$ is $k-1$. The set of
means ranges over nonempty finite systems on infinite ambient types
to allow arbitrary finite extensions. In particular the two numerical
least upper bounds are the specializations $r=6$ and $r=18$.

The upper bound uses \lean{RayleighPrice}, \lean{FourLevels},
\lean{FourSums} and \lean{CentralArithmetic}. The populations are
treated in \lean{CentralTable} and \lean{CentralEntries}. For sharpness
the formal proof uses a group construction as in
Section~\ref{sec:lift}, with \lean{FourRealization},
\lean{EqualIncidence} and \lean{RealizedCritical}. The arguments
in Sections~\ref{sec:small} and \ref{sec:stability} on the reduced
scale, all multiples, and stability are separate written arguments.
The \src{fc/verification.md}{verification notes} describe the scope
in detail. We rebuilt \lean{ExactAverage} and inspected the axioms of
the three supremum statements for this version.

\paragraph{AI disclosure.}
This paper develops results from the project of Shenhao Huang
\cite{project}. OpenAI Codex contributed to the mathematical arguments,
formalization and verification code and generated most of this text.
This version has not undergone independent human peer review.

\end{document}